\documentclass[11pt]{amsart}
\ifdefined\pdftexversion\usepackage[T1]{fontenc}\fi
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Ordering tangent lines]{Ordering tangent lines and the volume of a convex hull}
\begin{abstract}
We give a sufficient condition on the tangent lines of a connected
set of finite length for the sharp convex-curve volume bound to hold.
Each sample of $d+3$ lines must admit an ordering and choices of
representatives for which the ordered maximal minors have one sign,
almost surely. The order need have no relation to the way the set
is traced. We estimate the error when some samples fail this test.
We also prove that equality in the absolute determinant bound forces
a path with minors of constant sign in its own order, provided the
tangent distribution gives zero mass to every hyperplane.
\end{abstract}
\maketitle
\section{The question}
Which connected set of length one encloses the largest volume
in its convex hull? Already for a path in space it is difficult
to justify the restriction to convex curves. See \cite[II.4]{K}
for the problems of Zalgaller and Gori, Nudel'man \cite{N} for
convex curves and Tilli \cite{T} for the absolute determinant
inequality. We study a condition which permits both branching
and arbitrary rearrangement of the tangent directions.

Let $d\ge3$. Call a finite list of lines through the origin
\emph{orderable} if, after permuting them and choosing unit vectors
on them, the determinants of all increasing $d$-tuples have
the same nonzero sign. For a probability law $\mu$ on lines put
\[
 \beta=\Pr\{\text{a sample of size }d+3\text{ fails the test}\},
 \qquad D=\mathbb E|\det(X_1,\ldots,X_d)|,
\]
where all samples are independent with law $\mu$ and the $X_i$ are unit representatives. We assume throughout
that every linear hyperplane has $\mu$-measure zero. Equivalently
the determinant is almost surely nonzero, by successive conditioning
in one direction and sampling all $d$ lines in a hyperplane in the other.

Put $m=\lfloor d/2\rfloor$ and set
\[
 \omega_j=\begin{cases}(2j-1)\pi&d=2m,\\2j\pi&d=2m+1,\end{cases}
 \qquad C_d=\frac{d^{-d/2}}{d!}\prod_{j=1}^m\frac2{\omega_j}.
\]
Let $w$ have the successive coordinate pairs
$\sqrt{2/d}(\cos\omega_j t,\sin\omega_j t)$ and, for odd $d$,
one further coordinate $1/\sqrt d$. Define $H(t)=\int_0^t w(s)\,ds$
on $[0,1]$.

\begin{theorem}\label{main}
Let $E\subset\R^d$ be compact and connected, of length
$0<L=\mathcal H^1(E)<\infty$. Use the tangent line distribution
for normalized length, subject to the hyperplane assumption above.
Then
\[
 \frac{\vol_d(\conv E)}{L^d}\le\frac{D}{(d!)^2}
 \le C_d+\frac{2d}{(d!)^2}\binom{3d-2}{d+3}\beta .
\]
If $\beta=0$, equality with $C_d$ holds precisely for isometric
copies of $LH([0,1])$. The same assertions hold for rectifiable
paths with parametrized length and its tangent law, with equality
requiring a single traversal up to isometry and reparametrization.
\end{theorem}

For example, in space let almost every tangent line meet the
boundary of a fixed strictly convex planar body in an affine
plane missing the origin. Suppose its intersection point has
an atomless law. Any three distinct points on the boundary
are affinely independent and their orientations agree in boundary
order. Thus the volume is at most $L^3/(18\sqrt3\pi)$, with
equality only for the specified helix. The oval can have arbitrary
shape. A circular section gives the familiar example of directions
on a double cone.

\section{An order from small samples}
\begin{lemma}\label{glue}
Let $n\ge d+3$ lines be in general position, meaning any $d$
are independent. If every $d+3$ are orderable, so is the whole list.
\end{lemma}
\begin{proof}
We regard circular orders as identical under reversal.
Project four labels to the two-dimensional quotient by the span
of any other $d-2$ labels. The resulting points on the projective
line have a circular order. On an orderable list this is just
the induced circular order. Indeed, move the quotient labels
to the front of each determinant in their own order. Each
remaining vector contributes one sign per quotient label that
followed it. Absorb those signs in the representatives. All
increasing two by two determinants now agree in sign, so the
vectors after the first lie in one open half-plane in angular order.

Exchanging one quotient label uses at most $d+3$ labels including
the four in question. Thus the projected order is independent of
the quotient labels, by successive exchanges. Any five labels
have coherent four-point orders by adjoining $d-2$ others.

Here are details of the gluing step. Cut at a fixed label $p$.
Each triple of other labels now has a specified middle element,
and on each four these specifications come from a linear order.
Fix $a,b$ among the remaining labels and put $b$ to the right
of $a$. Put $x$ to the left if $a$ lies between $x$ and $b$,
and otherwise to the right. By considering $a,b,x,y$, two labels
are on opposite sides exactly when $a$ is between them.
On each side order by increasing distance in the order from $a$,
placing $x$ nearer than $y$ if $x$ is between $a$ and $y$.
Transitivity and agreement with every triple follow by considering
$a,x,y,z$ in a realizing linear order. Reverse the nearer-first
order on the left. Reinserting $p$ gives the required circular
order also on fours omitting $p$, by coherence on five and the
uniqueness of a linear order up to reversal from its middle elements.

Cut this circle anywhere. On each $d+2$ labels the chosen order
differs from an orderable one only by rotation and reversal,
since the four-point projections determine the circle there.
Reversal contributes a common sign, and moving the first label
to the end contributes $(-1)^{d-1}$ on minors containing it.
Consequently, writing $F(I)$ for the sign bit of the sorted
minor in fixed representatives, on each such restriction
\[
                F(I)=c+\sum_{i\in I}u_i\pmod 2
\]
for some local bits. For distinct $i,j$, the sum
$r_{ij}=F(A\cup\{i\})+F(A\cup\{j\})$ is independent of the
$(d-1)$-set $A$ avoiding both. Indeed a single exchange is
covered by the displayed formula on $d+2$ labels. Taking a common
$A$ avoiding three labels gives $r_{ij}+r_{jk}=r_{ik}$.
Fix $o$ and take $u_o=0$, $u_i=r_{io}$ for $i\ne o$.
Now $F(I)+\sum_{i\in I}u_i$ is invariant under a single exchange
and hence constant. These bits give the desired choices of signs.
\end{proof}

\section{The signed integral}
For a measurable $v:[0,1]\to\R^d$ of norm at most one put
\[
 S(v)=\int_{0<t_1<\cdots<t_d<1}
       \det(v(t_1),\ldots,v(t_d))\,dt_1\cdots dt_d.
\]
\begin{lemma}\label{signed}
$|S(v)|\le d!C_d$, with equality exactly when $v=Qw$
almost everywhere for a fixed orthogonal matrix $Q$.
\end{lemma}
\begin{proof}
Let $f_i$ be the coordinate functions, regarded as vectors of
real $L^2[0,1]$. Their Gram matrix has trace at most one.
If dependent they give zero. Otherwise orthonormalizing the
rows extracts from $S$ the square root of the Gram determinant,
at most $d^{-d/2}$, with equality only for Gram matrix $I/d$.

For the orthonormal rows $g_i$ put
$Kf(s)=\int_0^1\operatorname{sgn}(t-s)f(t)\,dt$.
The signed integral is the Pfaffian of
$(\langle g_i,Kg_j\rangle)$, bordered in odd dimension by
a first row with entries $\int g_i$ and the negative first column.
Indeed expand the Pfaffian over matchings, assigning a time
variable to each real row. The integrand is $\prod_i g_i(t_i)$
times the Pfaffian of the sign matrix
$(\operatorname{sgn}(t_j-t_i))$, with border of ones when needed.
For increasing times this Pfaffian is one by expansion along
the first row. Permuting times supplies the alternating signs
of the determinant.

In even dimension the singular planes of $K$ are spanned by
the cosine and sine of frequency $(2j-1)\pi$, with singular
value $2/((2j-1)\pi)$ for $j\ge1$. This follows by integration,
and completeness follows by multiplying the complex Fourier
basis by $e^{i\pi t}$. The determinant in absolute value of
the compression to the row space is at most the product of
the first $d$ singular values. Indeed the volume of the images
of the rows can only decrease on projection, and its square
before projection is a weighted sum of squared products of
singular values by Cauchy--Binet in the singular basis. The
weights are squared minors of the orthonormal frame and sum
to one, by finite truncation and passage to the limit.
The strict gap after $d$ forces the top subspace for equality,
since its squared projection minor must be one. This invariant
subspace attains equality. Taking the square root gives the claim.

In odd dimension change the orthonormal frame to concentrate
the means in its first member. Expansion at the border gives
the length of the projection of the constant function $1$ onto
the row space, at most one, times the absolute Pfaffian on
the remaining mean-zero rows, in absolute value. On the mean-zero
space the compression of $K$ has the same description with
frequencies $2j\pi$, since projection removes the constant of
integration. Equality therefore requires and suffices that the
span contain $1$ and the first $m$ such planes. Restoring
the Gram factor gives exactly the frames in the statement.
\end{proof}

\section{A measurable ordering and the exceptional samples}
Choose $d-2$ independent reference lines $P$ for projection,
then $d-1$ further independent lines $A$ for signs, all with
law $\mu$. Use a measurable orthonormal frame in the quotient
(for instance by Gram--Schmidt on projected coordinate vectors)
and order the other lines by projected angle modulo $\pi$
in $[0,\pi)$. Conditional on almost every $P$, the projected
law is atomless by general position. Fix representatives of
$A$ measurably, say with first nonzero entry positive. For a
fresh line $x$ take the unique unit representative $u(x)$
making the sorted determinant on $A\cup\{x\}$ positive.
Null exceptional choices can be made arbitrarily.

For fixed references let $Z$ be the determinant of the $u(x)$
on a sorted fresh sample of size $d$, and let $p=\Pr(Z>0)$
conditionally. Two independent such samples have disagreeing
signs with conditional probability $2p(1-p)$. Change the samples
one entry at a time, sorting again after each change. Each step
uses $3d-2$ lines including the references. If these are orderable,
the projected order on the labels outside $P$ agrees with a
realizing order up to rotation and reversal. Thus there exist
representatives giving constant sign in the projected order.
Relative to these representatives, the rule with $A$ multiplies
every fresh vector by the same sign, since the change on $A$
is fixed. The two determinants therefore agree in sign.
Lemma~\ref{glue} and the union bound give
\[
 \mathbb E_{P,A}\min(p,1-p)\le\mathbb E_{P,A}2p(1-p)
             \le d\binom{3d-2}{d+3}\beta .
\]

For each admissible choice of references let $T$ be the projected
angle transformed by its distribution function. It is uniform
on $[0,1]$ and preserves the sample order almost surely. Put
$v(t)=\mathbb E[u(x)\mid T=t]$. The conditional mean has norm
at most one. Independence and multilinearity give
$\mathbb E[Z\mid P,A]=d!S(v)$ by conditioning on the ranks
$T$ of the individual samples. Since $|Z|\le1$, multiplying
by the majority sign yields
\[
 D=\mathbb E[|Z|\mid P,A]\le d!|S(v)|+2\min(p,1-p).
\]
Averaging proves the second bound of Theorem~\ref{main}.
In particular this argument needs no assumption that projecting
the line determines it uniquely.

\section{The geometric equality condition}
We give details because even a perfect order on tangent lines
does not determine the order of traversal. Normalize length to
one. For a polygonal tree with edges $e_i$ (crossings in its
realization are allowed) the elementary estimate is
\begin{equation}\label{tree}
 d!\vol_d(\conv E)\le\sum_{i_1<\cdots<i_d}
                  |\det(e_{i_1},\ldots,e_{i_d})|.
\end{equation}
Indeed attaching a segment $e$ to a hull in dimension $k$
increases volume by at most $|e|/k$ times the old hull's
projection volume perpendicular to $e$. Sum the pyramids
over visible facets, bounding each height by the outward
normal component of $e$. The projected visible facets have
disjoint interiors. In smaller affine dimension use the pyramid
formula directly. Remove leaves successively, applying the
same argument to the projected remaining tree at each term.
At dimension one bound width by the sum of absolute increments.
Every unordered subset occurs once, by taking its first removed
member, then its first remaining member in the projection,
and so on. Successive projected lengths multiply to the
absolute determinant. In particular the removal order can
depend on the dimension and previous selections.

For a finite tree of rectifiable arcs take inscribed polygonal
trees with mesh tending to zero on each arclength interval.
The chord velocities are averages of unit tangents and converge
almost everywhere. By dominated convergence the sum in
\eqref{tree} tends to the integral of the absolute determinant
over all ordered choices of parameters divided by $d!$
(here all permutations are included). Repeated edges give
zero. Hulls converge in Hausdorff distance, hence in volume.
This also applies directly to a path with multiplicity.

For a general continuum use nested finite trees in $E$. Join
successive members of a countable dense set to the preceding
tree by injective rectifiable arcs, stopping at first contact
and splitting edges as necessary. Such arcs exist by
Alberti and Ottolini \cite[Proposition 3.4]{AO}. The hulls
converge to $\conv E$. The length measures of these trees
are dominated by length on $E$, with agreeing tangent lines
almost everywhere on each tree. For clarity, $E$ is itself
rectifiable: traversing each tree twice gives uniformly
$2$-Lipschitz surjections from $[0,1]$ onto the trees, and
a uniformly convergent subsequence covers $E$. The tangent
agreement follows by differentiation on rectifiable sets.
This proves the first inequality of Theorem~\ref{main}.

\begin{lemma}\label{rigid}
Under the hyperplane hypothesis, equality in the first inequality
of Theorem~\ref{main} implies that $E$ is traced by a path of
length one. For such a path, or for a parametrized path attaining
its own determinant bound, the velocity determinants have one
sign almost everywhere on the increasing simplex.
\end{lemma}
\begin{proof}
Suppose first that $E$ contains three simple arcs of positive
length meeting only at their shared initial point. Start the
tree construction with this triod. Keep a shorter closed inner
triod $B$ and fix a positive-length outer subarc $J$ of one arm
disjoint from $B$. For a linear functional $f$ put
\[
 b(f)=\int_B|f(\tau)|\,d\mathcal H^1-
                (\max_B f-\min_B f),
\]
where $\tau$ is a unit tangent. For $f\ne0$ this is positive:
the unique simple path between extrema uses at most two arms,
and the third has positive variation by the hyperplane hypothesis.

In the polygonal proof remove everything outside $B$ first,
in the same order at every projection, marking the endpoints
of $B,J$ in all subdivisions. Whenever the first $d-1$ selected
edges belong to $J$, the final width is bounded by the width
of the polygonal $B$ plus absolute increments of all remaining
outside edges. Thus the saving in \eqref{tree} is at least
the sum over these selections of the polygonal version of
$b(f)$ for $f(z)=\det(e_{i_1},\ldots,e_{i_{d-1}},z)$.
This expression incorporates the projected length factors.
By homogeneity, dividing each chord by its parameter length
provides the corresponding integration weights. In the limit
the saving is at least
\[
 \frac1{(d-1)!}\int_{J^{d-1}}
 b\big(\det(\tau(s_1),\ldots,\tau(s_{d-1}),\,\cdot\,)\big)
                   \,ds_1\cdots ds_{d-1}>0.
\]
Indeed the width converges by uniform approximation, variation
by convergence of chord velocities, and the integrands are
bounded by the length of $B$. Independence of the sampled
directions in the linear algebra sense holds almost everywhere.
This saving is independent of later trees, excluding equality.

Without a triod every finite tree in the construction is a
path. Its extensions add only at the ends. Parametrize these
paths consistently by arclength on nested intervals. The union
has length at most one, and its map extends continuously to
the closed limiting interval, covering $E$ by density. Since
$\mathcal H^1(E)=1$, the interval and the path have length one.

Write $v$ for the arclength velocity of a path attaining the
bound. Fix $1\le j\le d$. At the first $j-1$ removal levels
remove from the left, and at the next $d-j$ from the right.
For any selected $d-1$ edges in increasing order this leaves
the gap between the $(j-1)$st and $j$th selected edges, with
the path ends used at the extremes. The saving at the width
step is the variation minus the oscillation on tthe stated gap for
the determinant functional of the selected edges. As above,
pass to the limit. More explicitly, for $0<s_1<\cdots<s_{d-1}<1$,
$s_0=0,s_d=1$, write $f_s=\det(v(s_1),\ldots,v(s_{d-1}),\,\cdot\,)$.
The total deficit in the limiting \eqref{tree} is at least
\[
 \int_{s_1<\cdots<s_{d-1}}\left(
 \int_{s_{j-1}}^{s_j}|f_s(v(t))|\,dt
 -\operatorname{osc}_{[s_{j-1},s_j]}(f_s\circ\gamma)\right)ds ,
\]
where $\gamma$ is the path. Indeed distinct parameter cells
eventually occur almost everywhere, the gap endpoints converge
and the polygonal paths converge uniformly. Dominated convergence
applies as before. Equality forces almost every such scalar
path on its gap to be monotone, since variation equals oscillation
only in that case. Thus determinant sign is almost everywhere
constant on almost every section parallel to each coordinate
axis of the increasing simplex. Zeros have measure zero.
On any open product box inside the simplex, two independent
uniform points therefore have equal signs almost surely by
changing one coordinate at a time. The constants on intersecting
boxes agree. A countable basis of boxes and connectedness finish
the proof.
\end{proof}

\section{Attainment and the finite comparison}
We record the elementary volume formula needed for attainment.
Suppose steps $e_1,\ldots,e_n$, $n\ge d$, have all increasing
maximal minors of the same nonzero sign. Write $q_i$ for the
partial sums starting with $q_0=0$. All ordered affine determinants
on $d+1$ vertices have this sign by expanding the differences
over disjoint consecutive blocks. In particular the path is
injective since any four vertices are affinely independent.
Then
\[
 d!\vol_d(\conv\{q_0,\ldots,q_n\})=
             \sum_{i_1<\cdots<i_d}|\det(e_{i_1},\ldots,e_{i_d})|.
\]
Indeed cone from $q_0$ to all facets missing it. A list of $d$
other vertices gives such a facet exactly when every omitted
vertex has an even number of listed vertices before it, by the
affine signs and comparison with $q_0$. Thus the list is formed
of successive adjacent pairs, with $q_n$ appended in odd dimension.
Expand the simplex determinant using consecutive differences
starting from $q_0$. Each increasing step tuple occurs once:
the $k$th pair has vertex indices $i_{2k}-1,i_{2k}$, and each
odd-indexed step lies in the corresponding intervening block.

This gives a finite comparison for Gori's problem \cite{G}.
Consider any connected system of $n\ge d+3$ segments in general
linear position as regards their directions, passing the test
of Lemma~\ref{glue} on every $d+3$. Subdivide at intersections
and take a spanning tree on the subdivision vertices. Its hull
is unchanged. In \eqref{tree} restore omitted pieces on the
right and combine parallel pieces of each segment by additivity
of absolute determinants along a ray. By Lemma~\ref{glue} the
resulting bound is attained by a convex arc with exactly the
original lengths, permuted and with suitable directions.
This compares every passing system with a convex competitor.

Finally suppose $\beta=0$ and equality holds with $C_d$.
By Lemma~\ref{rigid} the actual velocity satisfies
$D=d!|S(v)|$. Hence Lemma~\ref{signed} identifies the path
up to isometry. Conversely the determinants of $w$ on distinct
increasing times in $(0,1)$ never vanish. In complex exponential
coordinates the frequencies, in units of $\pi$, run from
$-(d-1)$ to $d-1$ in steps of two. Removing a nonzero factor
in each column leaves a Vandermonde matrix in $e^{2\pi i t}$.
The sign is constant by continuity. This proves general position
almost surely and $\beta=0$. The path is injective by its last
coordinate in odd dimension and by the first frequency pair in
even dimension. All inscribed polygonal steps have the required
signs by integration over successive intervals. Passing to the
limit in the volume formula gives $|S(w)|/d!=C_d$, completing
Theorem~\ref{main}.

\medskip
The accompanying Lean file \texttt{Item20Order.lean} verifies
the exchange argument for the sign ratios, the correction by
label bits given the ratios, and an absolute value identity.
The ordering, analytic and geometric arguments are hand proofs.

\end{document}